\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\hypersetup{pdftitle={Uniform Spectral Gap and Stability for the Spin-2 Square-Lattice AKLT Model with Free Boundaries},pdfauthor={Runze Zhong}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\ran}{ran}

\newcommand{\id}{\mathbf 1}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}

\title{Uniform Spectral Gap and Stability for the Spin-2 Square-Lattice AKLT Model with Free Boundaries}
\author{Runze Zhong\\[3pt]
\small Institute of Automation, Chinese Academy of Sciences\\
\small University of Chinese Academy of Sciences, Beijing, China}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove a uniform spectral gap above the full ground space of the spin-2
AKLT Hamiltonian on every square-lattice rectangle with four free sides and
both lengths at least two. The ground-space dimension grows exponentially
with the perimeter. Starting from the classical hard-boundary coupling of
Aronow and Lopatto, we compare the boundary Gram operator of one wing with
the product of its marginals on the cut side and the remaining three sides.
A reference system with at most eight unsaturated sites then controls a
physical cut of arbitrary length. Recursion over overlapping rectangles
gives the gap. We also obtain a gap on all simple tori, including those of
fixed circumference. In free squares, boundary effects on fixed local
observables decay exponentially with the buffer width. By the stability
theorems of Nachtergaele, Sims and Young, weak quasi-local perturbations with stretched-exponentially decaying interaction terms
preserve the bulk GNS gap and the finite-torus gap uniformly on all simple
tori, without an aspect-ratio restriction.
\end{abstract}

\section{The Hamiltonian and the boundary problem}
Let $\Lambda=[W]\times[H]\subset\mathbb Z^2$, where $[m]=\{1,\ldots,m\}$.
At every site, including every corner, take the irreducible spin-2 space
$V_4=\operatorname{Sym}^4\C^2$. For a nearest-neighbour edge $e$ let $p_e$
be the orthogonal projection onto total spin 4 at its endpoints. Write
\[
 H_\Lambda=\sum_{e\subset\Lambda}p_e,\qquad G_\Lambda=\operatorname{proj}\ker H_\Lambda .
\]
Each internal edge has coefficient one. There are no exterior edges or
boundary fields.
\paragraph{Classical coupling hypothesis $\mathbf{(H)}$.}
On each sufficiently large square $[-M,M]^2$, consider the classical
$\mathbb S^2$ spin law with bond weight $1+n_x\cdot n_y$ and a fixed
exterior. For any two exteriors differing at one adjacent site there is a
coupling for which the expected number of unequal interior spins is at most
$\Delta_M$, with a common $\Delta_M/(2M+1)\to0$ as $M\to\infty$.

\begin{theorem}[Free rectangles]\label{th:main}
Assume $\mathbf{(H)}$. There exists $g>0$ such that $H_\Lambda\ge g(\id-G_\Lambda)$ for all
integers $W,H\ge2$. The inequality holds on the entire physical Hilbert space,
uniformly over all aspect ratios.
\end{theorem}
\begin{corollary}\label{co:physical}
For the spin-2 square-lattice AKLT model, the uniform lower bound of
Theorem~\ref{th:main} holds on every free rectangle of side lengths at least two.
\end{corollary}
\begin{proof}
Proposition~4.4 of Aronow and Lopatto supplies $\mathbf{(H)}$ from their
window estimate (W), established via Theorems~5.9, 7.4 and~8.1 (assembled in
Section~8.4) of~\cite{AL}.
\end{proof}
We began studying open rectangles in October 2026. While this work was in
progress, Aronow and Lopatto established an explicit spectral gap for doubly
periodic rectangles when both circumferences are sufficiently large (of either
parity), identified the ground vector on every simple torus, and proved
uniqueness of the infinite-volume frustration-free state using open-box ground
states~\cite[Theorem 1.1, Corollary 3.3 and Appendix F]{AL}. Taking only
their classical hard-boundary coupling~$\mathbf{(H)}$ as a modular input, the
present paper establishes four results for the undecorated spin-2 square-lattice
model: (i)~a uniform spectral gap on every free-boundary rectangle $W,H\ge2$,
uniformly over all aspect ratios (Theorem~\ref{th:main}); (ii)~a uniform gap
on all simple tori $L,N\ge3$, including fixed short circumferences down to
three with arbitrary length (Theorem~\ref{th:torus}); (iii)~exponential local
topological quantum order (LTQO) in operator norm on the entire open-box
ground space (Theorem~\ref{th:ltqo}); and (iv)~perturbative stability of both
the infinite-volume bulk GNS gap and the finite-torus gap uniformly over all aspect ratios
under weak quasi-local perturbations with stretched-exponentially decaying interaction terms (Corollaries~\ref{co:bulk}
and~\ref{co:stable-tori}).

On an open rectangle, the ground-space dimension grows exponentially with the
perimeter as $3^4 2^{2W+2H-8}$. Its boundary vectors need not be products, the
physical inner product on them depends on the rectangle, and dividing a
block-ground vector by a fixed valence-bond state can leave degrees of freedom
at a free edge inside the block. In our gap proof, the classical coupling
controls both a bounded, two-sided comparison of the boundary Gram operator
for one whole side (Proposition~\ref{pr:gram}) and the uniform gap of a
pinned reference system with at most eight unsaturated sites
(Appendix~\ref{sec:ref}); it is this separate gapped reference system that
turns the boundary comparison into a uniform contraction at a physical seam of
arbitrary length (Proposition~\ref{pr:angle}). In Section~\ref{sec:ltqo},
the same coupling on an intact inner rectangle controls the joint classical
marginal on the inner neighbour ring and yields exponential LTQO directly.

\paragraph{Related work.}
Our analysis builds on the AKLT valence-bond framework~\cite{AKLT}, boundary
operators for projected entangled pair states~\cite{KLP}, and recursive gap
criteria for frustration-free Hamiltonians~\cite{KL}. Kennedy, Lieb and
Tasaki described finite-volume valence-bond ground states and proved
exponential decay of two-point correlations on the periodic square
lattice~\cite{KLT}. On two-dimensional degree-3 and decorated lattices,
spectral gaps were established analytically on decorated hexagonal lattices by
Abdul-Rahman, Lemm, Lucia, Nachtergaele and Young~\cite{ALNY}, by finite-size
criteria on the hexagonal and other degree-3 lattices by Lemm, Sandvik and
Wang~\cite{LSW} and by Pomata and Wei~\cite{PW}, and via boundary-state
factorization on the hexagonal lattice by Kastoryano~\cite{Kastoryano};
Jackson, Nachtergaele and Young proved local indistinguishability for the
hexagonal and Lieb AKLT models~\cite{JNY}. For the undecorated square
lattice, Guo, Pomata and Wei obtained a weighted finite-size sufficient
condition for a spectral gap~\cite{GPW}.

\paragraph{Polynomial conventions.}
Give $V_d$ the inner product in which $x^{d-j}y^j$ are orthogonal of squared
norm $\binom dj^{-1}$. Identifying two spinors gives a map
$J:V_k\otimes V_l\to V_{k+l}$ with $JJ^*=\id$, by Vandermonde's identity.
Thus $J^*J$ projects onto the largest total spin and $\ker J$ comprises the
multiples of $[uv]=x_u y_v-y_u x_v$ (by divisibility on proportional spinors,
or by dimension). For the polynomial divisibility argument, see Kirillov and Korepin,
Theorem~2 in the arXiv version of~\cite{KK}. Distinct edge factors are relatively prime. On a box $D$,
multiplication $U_D$ by the product of all internal edge factors maps
$\bigotimes_x V_{4-\deg_D(x)}$ bijectively onto its ground space.
The four corners leave dimension three each, the other boundary sites
dimension two each, giving the count above. An edge factor can be inserted
between any two residual sites of degree at most three with squared singular
values between universal positive constants. Indeed multiplication is injective
on each of finitely many local spaces $V_k\otimes V_l$ and acts as the identity
on all spectator variables. We use the same observation after lowering the
output degrees at endpoints of removed edges.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[x=.66cm,y=.63cm,font=\small]
  \fill[blue!7] (-.28,-.28) rectangle (3.28,4.28);
  \fill[blue!7] (6.72,-.28) rectangle (10.28,4.28);
  \fill[orange!14] (3.72,-.28) rectangle (6.28,4.28);
  \foreach \x in {0,1,2,3,4,6,7,8,9,10}{\draw[black!44] (\x,0)--(\x,4);}
  \foreach \y in {0,...,4}{
    \draw[black!44] (0,\y)--(4,\y) (6,\y)--(10,\y);
    \draw[red!65!black,dashed,thick] (4,\y)--(6,\y);
  }
  \foreach \x in {0,1,2,3,4,6,7,8,9,10}{
    \foreach \y in {0,...,4}{\fill[black!58] (\x,\y) circle (1.45pt);}
  }
  \foreach \x in {3,7}{\draw[blue!75!black,very thick] (\x,0)--(\x,4);}
  \foreach \x in {0,1,2,8,9,10}{
    \foreach \y in {0,4}{\fill[black] (\x,\y) rectangle ++(.10,.10);}
  }
  \foreach \x in {0,10}{\foreach \y in {1,2,3}{\fill[black] (\x,\y) rectangle ++(.10,.10);}}
  \foreach \x in {3,4,6,7}{\foreach \y in {0,4}{
    \filldraw[fill=white,draw=red!65!black,line width=1.1pt] (\x,\y) circle (3.1pt);}}
  \node at (1.35,4.95) {$D_L$}; \node at (8.65,4.95) {$D_R$};
  \node at (3,-.67) {$S_L$}; \node at (4,-.67) {$Y_L$};
  \node at (6,-.67) {$Y_R$}; \node at (7,-.67) {$S_R$};
  \node[above,text=red!65!black] at (5,4.3) {$F$};
  \node[left] at (-.30,2) {$O_L$}; \node[right] at (10.30,2) {$O_R$};
\end{tikzpicture}
\caption{A vertical matching cut. The dashed edges form $F$. The two columns
$Y_L,Y_R$ carry their original physical spin~2 throughout. Each deep wing has
one facing side $S$ (blue), including both of its corner sites. Its three other
sides, with those two corners omitted, form $O$. Only the reference model pins
the exterior slots on $O$. After the matching is restored, its eight circled
sites can still have free exterior slots. All slots on the original exterior
are free in Theorem~\ref{th:main}.}\label{fig:seam}
\end{figure}
\begin{figure}[p]
\centering
\begin{tikzpicture}[font=\small,
 proofnode/.style={draw=black!55,rounded corners=2pt,align=center,inner sep=5pt,text width=4.75cm,minimum height=9mm},
 wide/.style={proofnode,text width=10.4cm},
 arrow/.style={-{Latex[length=2mm]},black!70,line width=.65pt}]
\node[wide,fill=blue!7] (hard) at (0,0)
 {Hard-boundary coupling (H)\\Aronow--Lopatto, Proposition 4.4};
\node[proofnode] (mix) at (-2.9,-1.55) {Weighted coupling in an intact box\\Lemma~\ref{le:mix}};
\node[proofnode] (ref) at (2.9,-1.55) {Gap of the pinned reference\\Lemma~\ref{le:sat}};
\node[proofnode] (gram) at (-2.9,-3.12) {Whole-side Gram comparison\\Proposition~\ref{pr:gram}};
\node[proofnode] (eight) at (2.9,-3.12) {Release at most eight sites\\Lemma~\ref{le:release}};
\node[wide] (angle) at (0,-4.80) {Angle at a physical matching cut, Proposition~\ref{pr:angle}};
\node[wide] (overlap) at (0,-6.11) {Ordered cuts and a summable loss in the rectangle recursion};
\node[wide,fill=orange!12] (gap) at (0,-7.42) {Uniform gap above the full free-boundary kernel, Theorem~\ref{th:main}};
\draw[arrow] (hard.south)--(mix.north); \draw[arrow] (hard.south)--(ref.north);
\draw[arrow] (mix)--(gram); \draw[arrow] (ref)--(eight);
\draw[arrow] (gram.south)--(angle.north); \draw[arrow] (eight.south)--(angle.north);
\draw[arrow] (angle)--(overlap); \draw[arrow] (overlap)--(gap);
\node[proofnode,fill=blue!7] (order) at (-2.9,-9.22)
 {Joint coupling of the inner neighbours\\and quantum preparation\\Local order, Theorem~\ref{th:ltqo}};
\node[proofnode] (torus) at (2.9,-9.22)
 {Finite-size comparison and\\fixed-circumference gluing\\Torus gap, Theorem~\ref{th:torus}};
\draw[arrow] (mix.west) -- (-6.18,-1.55) |- (order.west);
\draw[arrow] (gap.south -| torus.north)--(torus.north);
\node[wide,fill=orange!12] (pert) at (0,-11.62)
 {Open-box gap and local order: bulk GNS stability, Corollary~\ref{co:bulk}.\\
 Torus stability at arbitrary aspect ratio, Corollary~\ref{co:stable-tori}.};
\draw[arrow] (gap.south) -- (pert.north);
\draw[arrow] (order.south)--(pert.north -| order.south);
\draw[arrow] (torus.south)--(pert.north -| torus.south);
\end{tikzpicture}
\caption{The comparison at a free seam needs both the boundary norm of a wing
and a gapped reference system. The weighted coupling also controls the interior
of an intact square. The two stability conclusions use the perturbation bounds
specified in Section~\ref{sec:bulk}.}\label{fig:dep}
\end{figure}

\section{Two comparisons for hard classical boundaries}\label{sec:mix}
With unit spins $n_x\in\mathbb S^2$ and normalized area measure, the classical
Gibbs density in a rectangle $D$ is proportional to
\[
 \prod_{\{x,y\}\subset D,\ x\sim y}(1+n_x\cdot n_y)
 \prod_{x\in D,\,y\notin D,\,x\sim y}(1+n_x\cdot\eta_y).
\]
All exterior spins $\eta_y$ are fixed. The partition function is positive
since each factor is positive almost everywhere. Throughout the following
reduction we assume $\mathbf{(H)}$. Fix an odd $b$
such that $\Delta_{(\ell-1)/2}\le b/96$ for each odd $\ell\in[b,2b]$.
Let $k$ be the number of these lengths, so $k\ge b/2$.

\begin{lemma}\label{le:mix}
Suppose both lengths of $D$ are at least $2b$. There is a reversible
square-block heat bath with gap at least $1/2$, for every hard exterior.
If two exteriors differ only on $Y$, then at any $i\in D$
\[
 \|\mu_i^\eta-\mu_i^{\eta'}\|_{\rm TV}
 \le \frac b2\sum_{y\in Y}\exp\{-\|i-y\|_\infty/(8b)\}.
\]
Here total variation is the supremum of the absolute event difference.
\end{lemma}
\begin{proof}
In a coordinate of length $n$, assign the start $j$ of an $\ell$-interval
the weight $1+b{\bf1}_{j=1}+b{\bf1}_{j=n-\ell+1}$. Update each contained
$\ell$-square by conditional resampling at the product of its two starting
weights divided by $kb^2$. The sum of one-dimensional weights containing a
given site lies between $b$ and $4b$: an endpoint anchor suffices for the
lower bound, and away from both anchors there are $\ell$ possible starts.
For a site immediately outside the interval there are at most two starts,
and endpoint bonuses occur only at the two lengths $x-1,n-x$. The sum of
these outside weights across lengths is at most $2k+2b$.
Thus each site has covering rate at least one and outside-neighbour rate
at most $2(4b)(2k+2b)/(kb^2)\le48/b$. The covering rate is at most 16 per
site or 32 for blocks touching a given edge.

A single interior disagreement is erased by a block containing it. For a
neighbouring block the classical input bounds expected new disagreements.
The net removal rate is at least $1-(48/b)(b/96)=1/2$. Denoting the total
clock rate by $\lambda$, a single random update contracts Hamming distance
by $1-1/(2\lambda)$, first for neighbouring configurations and then along a
coordinate path. The Markov operator is a positive self-adjoint average of
conditional expectations. A mean-zero bounded function has finite Hamming
Lipschitz seminorm, so its iterates decay in supremum norm at this rate times
a volume-dependent prefactor. The spectral theorem, followed by density of
bounded functions in $L^2$, gives the stated continuous-time spectral gap.

For the marginal, put $w_x=e^{-\|x-i\|_\infty/(8b)}$ and use the sum of
weights of disagreements as the distance. Within an affected block each
new weight is at most $e^{1/4}w_y<(4/3)w_y$ for a disagreement at $y$.
The corresponding interior removal rate is at least $1/3$. For a changed
external spin, the normal start is forced and has weight at most $3b$, the
tangential covering weight is at most $4b$. Thus the total affected rate
is at most 12, injecting expected weight at most $bw_y/6$ per unit time.
Couple along a coordinate path and telescope over changed exterior spins.
For stationary laws, their weighted Wasserstein distance $L$ satisfies
\[
 L\le (1-1/(3\lambda))L+(b/(6\lambda))\sum_{y\in Y}w_y .
\]
One may glue the conditional update couplings on the finite product of
spheres; the weighted Hamming cost is bounded and lower semicontinuous.
Since $w_i=1$, the marginal total variation is at most $L$.
\end{proof}

\section{One whole side in the physical boundary norm}
In a $w\times h$ wing $D$, let $S$ be a side of length $h$, including both
corner sites, and put $O=\partial D\setminus S$. Define the trace-one Gram
operator $M=U_D^*U_D/\Tr(U_D^*U_D)$ and its two marginal operators
$M_S=\Tr_O M,\ M_O=\Tr_S M$.
\begin{proposition}\label{pr:gram}
For each fixed $A\ge1$ there is $C_A<\infty$ such that for every
$2\le h\le Aw$ and $w\ge2$,
\begin{equation}\label{eq:gram}
 C_A^{-1}M_S\otimes M_O\ \le M\le C_A M_S\otimes M_O .
\end{equation}
\end{proposition}
\begin{proof}
The coherent-state identity $(d+1)\int |n;d\rangle\langle n;d|\,dn=\id$
expresses $M$ as the expectation of the tensor product of unit coherent
projectors of residual degrees $4-\deg_D(x)$. Its probability density on
all physical spins is proportional to the product of squared edge factors.
Changing $n_x$ to $-n_x$ on one sublattice makes the edge weight proportional
to $1+n_x\cdot n_y$ and applies the same variable change to the local
projectors. Positivity and their unit traces are preserved.

Remove the two perimeter bonds between $S$ and $O$ and lower the output
degree at each exposed end by one per removal. The residual source at each
site is unchanged. Before trace normalization, re-inserting these factors
compares the Grams in both directions with a universal constant by the local
insertion estimate. Trace normalization and either partial trace preserve
such a comparison, at a bounded cost. For bounded $h$ one may instead cut
all $h$ edges between the facing column and the next column. The separated
Gram is a product across $S|O$, giving \eqref{eq:gram} with constant depending
only on this upper bound for $h$. This covers the case where either length of
the inner rectangle is less than $2b$, since then $h\le A(2b+2)$. The $h$ insertions cost at most $2^h$ on the unnormalized Gram. Normalizing and comparing the two true marginals as below gives a factor at most $4^{3h}$.

Otherwise condition the outer ring on its two pieces $s,o$. The ring
density of the two-edge-deleted model has the form
$a(s)c(o)Z(s,o)$ up to normalization. Here $Z$ is the partition function of
the \emph{intact} inner rectangle with hard exterior given by that ring.
Each corner retains its full degree-two residual space; both corners of $S$
occur in $a(s)$. The interior partition function is strictly positive for
every fixed exterior, even at configurations where a ring weight is zero. Only its other $h-2$ sites
have an inward neighbour in the inner rectangle, one per site.
Change a single $S$ spin with an inward neighbour $i$ from $v$ to $u$, and
write $f_u=1+n_i\cdot u$. Integrating $f_u f_v$ against the same weight
with this single leg omitted gives the identity between \emph{hard} laws
\[
 \frac{Z(u,o)}{Z(v,o)}
   =\frac{\E_{\mu^{v,o}} f_u}{\E_{\mu^{u,o}} f_v}.
\]
For either law, conditional on all other spins, the density at $i$ is the
squared modulus of a product $P$ of $t\le4$ linear spinor factors. Multiplying
a normalized degree-$t$ monomial by $x$ has minimum squared singular value
$1/(t+1)$ over the whole space, as follows by taking ratios of the binomial
norms. By unitary invariance this holds for any unit linear factor. The
coherent-state normalization therefore gives $\E f_u\ge 2/(t+2)\ge1/3$.
Changing $o$ to $o'$ changes each logarithmic expectation by at most six
times the marginal total variation ($0\le f_u\le2$).

Telescope along the $S$ legs and apply Lemma~\ref{le:mix}. With $\xi=8b$,
the absolute logarithmic cross ratio of $Z(s,o),Z(s',o'),Z(s,o'),Z(s',o)$
is bounded independently of the lengths: for each adjacent side the sum is
bounded by $\sum_{a\ge0,j\ge1}e^{-\max(a,j)/\xi}$, and for the opposite
side by $h^2 e^{-(w-2)/\xi}$, bounded for $h\le Aw$.
Multiply out the cross-ratio inequality, include $a(s)c(o)a(s')c(o')$,
and integrate in $s',o'$. This compares the normalized ring law in both
directions with the product of its two actual marginals, without dividing
by a possibly zero perimeter weight. Integration against the same
positive, trace-one coherent-projector tensors preserves the Loewner order
on the full boundary space, not just on product vectors. To track
the original marginals, write $B^-,M^-$ for the unnormalized and normalized
cut Grams. Each singlet insertion has squared singular values in $[1/2,2]$:
on the two degrees $k,l\le3$ its eigenvalues in squared norm are
$(t+1)(k+l+2-t)/((k+1)(l+1))$, $0\le t\le\min(k,l)$.
Thus $B^-/4\le U_D^*U_D\le4B^-$ and $M^-/16\le M\le16M^-$.
Each partial trace preserves the latter order. If the cut comparison has
constant $K$, the joint Gram and its two marginals therefore give
\eqref{eq:gram} with constant $16^3K$.
\end{proof}

\section{From eight exposed sites to a seam of arbitrary length}
In an $n\times h$ rectangle cut the matching $F$ between columns $j,j+1$.
Let $P_j$ project onto the kernel with these edges deleted and let
$T_j=\prod_{f\in F}(\id-p_f)$. Its factors have disjoint supports.
Their simultaneous ground projector with $P_j$ is $G=G_\Lambda$.
\begin{proposition}\label{pr:angle}
If $j-1,n-j-1\ge\max(2,h/5)$ then
$\|(T_j-G)(P_j-G)\|\le q$ for a single $q<1$ independent of the rectangle.
\end{proposition}
\begin{proof}
Keep the two columns next to the matching as physical columns $Y_L,Y_R$.
Call the two remaining rectangles $D_L,D_R$ and take their facing sides
$S_L,S_R$ as in Figure~\ref{fig:seam}. In the polynomial source of the
cut ground space write $\mathcal L$ for the residual factors of the two
$Y$ columns and the facing sides after all nonmatching bonds have
been accounted for, and $\mathcal O$ for the residual factors on both
complements $O_L,O_R$. Multiplication $V$ by the vertical bonds in $Y$ and
the bonds from $Y$ to the facing sides acts trivially on $\mathcal O$.
Then $U=(U_{D_L}\otimes U_{D_R}\otimes\id_Y)V$ multiplies by every
nonmatching bond exactly once and parametrizes $\ran P_j$ injectively.
The matching acts only on the retained physical columns. Consequently
$B(f)=\|Uf\|^2$ and $D(f)=\|(\id-T_j)Uf\|^2$ evaluate the same
product Gram on $Vf$ and on $(\id-T_j)Vf$, respectively. Trace-normalizing
the wing Grams changes both by the same scalar.

Fill the exterior slots on each $O$ by a fixed product polynomial
$\chi=\chi_L\otimes\chi_R$. Impose this divisibility by one orthogonal
complement projection per site. After restoring the matching, the only
unsaturated sites in the reference system are the four ends of the two
$Y$ columns and the four ends of the two facing sides. By
Lemmas~\ref{le:sat} and~\ref{le:release} below, the reference Hamiltonian
has gap at least $g_8>0$. Its cut ground space is $U(\mathcal L\otimes\chi)$.

For a reference cut-ground vector $v$ perpendicular to the reference full
kernel, $T_jv$ stays perpendicular to it. For a nonmatching edge $a$, let
$F_a$ consist of the matching edges touching $a$, and put
$T_{\rm far}=\prod_{f\notin F_a}(\id-p_f)$. Since $p_av=0$ and $p_a$
commutes with $T_{\rm far}$,
\[
 \|p_aT_jv\|^2\le
 \left\|\left(\id-\prod_{f\in F_a}(\id-p_f)\right)T_{\rm far}v\right\|^2
   =\sum_{\varnothing\ne B'\subseteq F_a}\|E_{B'}v\|^2 ,
\]
where $E_{B'}$ projects onto the pattern of violations precisely $B'$.
Fixing any one edge in a nonempty $B'$ shows that this pattern is charged
at most six times. All onsite constraints are on $O$ and commute with
$T_j$. Thus $g_8\|T_jv\|^2\le6\|(\id-T_j)v\|^2$. For any reference cut
vector this yields the energy-distance estimate with coefficient
$g_8/(6+g_8)$ after subtraction of its reference-ground component.

In a single wing put $M^\chi=\langle\chi_D|M|\chi_D\rangle_O$ and
$s=\langle\chi_D,M_O\chi_D\rangle>0$. Equation~\eqref{eq:gram} with $A=5$
first gives $C_5^{-1}M_S\le M^\chi/s\le C_5 M_S$, and then compares
$M$ with $(M^\chi/s)\otimes M_O$ up to factors $C_5^{\pm2}$.
For both wings, $B$ and $D$ are each comparable up to $C_5^{\pm4}$ to
their reference form tensored with the same positive spectator metric,
with the same normalization factor. The zero subspace is
$\mathcal K=\ker[(\id-T_j)V|_{\mathcal L}]\otimes\mathcal O$,
because the wing Grams are positive definite and $V$ leaves $\mathcal O$
untouched. In an orthonormal basis of the spectator metric the reference
estimate holds componentwise. Comparing the energy and the infimum of
the squared norm over the same affine subspace gives
\[
 D(f)\ge \eta\inf_{k'\in\mathcal K}B(f-k'),\qquad
 \eta=C_5^{-8} g_8/(6+g_8)>0 .
\]
This quotient comparison includes arbitrary entanglement with $\mathcal O$
and permits the physical orthogonal complements for the two metrics to
differ. The matching-pass projection $T_j$ has norm at most $q=\sqrt{1-\eta}$
on $\ran(P_j-G)$.
\end{proof}

\section{Ordered cuts and recursion on the area}
\begin{proof}[Proof of Theorem~\ref{th:main}]
Orient the longest side horizontally and let its length be $n$ and the height
be $h$. Write $R_j=P_j-G$. The next split enforces the $j$th matching,
so $P_{j+1}\le T_j$ and $\|R_{j+1}R_j\|\le q$ for every admissible $j$.
For $a<j<b'$ there is an exact identity $R_{b'}R_jR_a=R_{b'}R_a$.
Indeed $P_j$ is the product of the ground projectors of $[1,j]$ and
$[j+1,n]$, each taken at full height. In $P_{b'}P_jP_a$, the shorter
prefix projector can be absorbed by the longer prefix and the shorter
suffix by the longer suffix, commuting past disjoint intervals.
Subtract $G$, which is below every projector involved. It follows by
insertion of all intermediate cuts and idempotence that
\[
 \big\|G_{[1,b']}G_{[a+1,n]}-G\big\|
 =\|R_{b'}R_a\|\le q^{\,b'-a}.
\]
Here $P_{b'}P_a=G_{[1,b']}G_{[a+1,n]}$ by the same nesting argument.

For sufficiently large $n$ put $d=\lfloor\sqrt n\rfloor$ and
$k=\lfloor n/(10d)\rfloor$. Place $k$ disjoint $d$-column overlap strips
within the central interval $[2n/5,3n/5]$, starting just after
$\lceil2n/5\rceil$. For an overlap $(a,b']$ use $[1,b']$ and $[a+1,n]$
as its two child boxes. Both children have area at most $3nh/5$ and the
deep wing on each side of every intermediate cut has width at least
$2n/5-1\ge\max(2,h/5)$. The intersection of the two child kernels is the
parent kernel since all edges are covered. On its orthogonal complement
the sum of the two complementary projectors is at least $1-q^d$,
by the principal-angle identity for two subspaces. If $\gamma_{\rm ch}$
is the minimum gap among all the children, summing their energy bounds
over the $k$ pairs gives
\[
 H_\Lambda\ \ge\ \gamma_{\rm ch}\frac{k}{k+1}(1-q^d)(\id-G).
\]
Indeed each original edge occurs once in each pair, with a second copy
only if both endpoints are in that pair's overlap. The overlaps are disjoint.
The multiplicative factor $f(n)$ satisfies $1-f(n)\le c/\sqrt n$:
$1/(k+1)\le10/\sqrt n$ and $q^{\lfloor\sqrt n\rfloor}$ decays faster.

Choose a fixed cutoff so that $f(n)\ge1/2$ beyond it and the described cuts
exist. Reorient each child along its own longest axis. Along any branch,
counting $s$ steps upwards from a leaf, the area grows at least as
$(5/3)^s$ and the longest side is at least $(5/3)^{s/2}$. The negative
logarithms of the factors sum to at most
$2c\sum_{s\ge0}(3/5)^{s/4}<\infty$, uniformly in the root. The finitely
many leaf shapes have side lengths at least two and a positive least
nonzero eigenvalue. Their minimum times this uniform product bound
proves the theorem. Thin rectangles are covered by the same recursion
using the bounded-$h$ branch of Proposition~\ref{pr:gram}.
\end{proof}

\section{A consequence for periodic rectangles}
\begin{theorem}\label{th:torus}
For simple square-lattice tori of circumferences $L,N\ge3$, the ground
space is one-dimensional and the spectral gap has a common positive lower
bound. This conclusion follows from the open-square gaps and finite-width
quantum comparisons.
\end{theorem}
\begin{proof}
Write $g_n$ for the gap of the free $n\times n$ square. When
$L,N\ge2n+1$ and $n\ge3$, translating that square gives the elementary
finite-size estimate
\begin{equation}\label{eq:periodic}
 \operatorname{gap}(H^{\rm tor}_{L,N})\ \ge\
 \frac{n(n-1)g_n-(n+1)}{(n-1)^2}.
\end{equation}
We give the counting argument because the two circumferences may differ
and have either parity. This is a Knabe-type finite-size
comparison~\cite{Knabe}. For weighted criteria, see~\cite{LX}.
Let $H_x$ be the open-square Hamiltonian at translate $x$, and put
$a=n(n-1)$, $c=(n-1)^2$. Every edge occurs $a$ times, so
$a g_n H\le\sum_x H_x^2$. A perpendicular pair of incident edges occurs
$c$ times and a collinear incident pair $c-1$ times. A disjoint pair
occurs at most $c$ times, by intersecting the sets of allowed starting
positions in both coordinates. For parallel edges in the same line, their
separation reduces the along-line count to at most $n-2$. The circumference
assumption prevents two distinct short lifts of a contributing pair.
Disjoint edge projectors commute, so their anticommutators are positive.
For a collinear incident pair use $-\{p_e,p_f\}\le p_e+p_f$.
Each edge has two collinear neighbours. Thus
$\sum_x H_x^2\le cH^2+(a-c+2)H=cH^2+(n+1)H$, giving~\eqref{eq:periodic}.
Theorem~\ref{th:main} permits a fixed $n$ for which the right side is positive.

It remains to treat finitely many short circumferences
$3\le h\le 2n$ with unrestricted length. We record the fixed-width
argument. For any transverse matching $F$ of $h$ edges, let $P$ be the
ground projector before inserting $F$ and $T=\prod_{f\in F}(\id-p_f)$.
This applies to a cut across an open-ended cylinder of circumference $h$,
and also to its end-to-end closing matching. There is a constant $c_h>0$
such that every $v\in\ran P$ satisfies
\[
 \|(\id-T)v\|^2\ge c_h\dist(v,\ran P\cap\ran T)^2 .
\]
To see this, strip from $v$ all nonmatching edge determinants touching an
endpoint of $F$, writing $v=Bu$. There are at most $6h$ stripped factors.
All remaining divisibility constraints avoid the matching endpoints.
On the resulting lower-degree polynomial spaces, fuse the two spinors
at $f$ by $\widetilde J_f$. The projections
$\widetilde J_f^*\widetilde J_f$ have disjoint supports. If $u_0$ is
the projection of $u$ onto their common kernel, then $Bu_0\in\ran P\cap\ran T$
and $\|u-u_0\|^2\le\sum_f\|\widetilde J_f u\|^2$.
Fusing $v$ at $f$ gives $B^{(f)}\widetilde J_f u$, where $B^{(f)}$ is
$B$ with the two endpoints identified. Each factor survives because the
graph is simple and $f$ itself was never stripped. In a three-cycle the
two bonds to a common neighbour can become a squared determinant after
fusion. Its multiplication map is still injective since the polynomial is
nonzero. The local multiplication
maps by $B^{(f)}$ are injective. For fixed $h$ their smallest singular values
have a common positive lower bound, and the norms of the maps by $B$ have a
common finite upper bound: there are finitely many incidence and degree
patterns and all other sites are spectators. Thus the physical fusion
energies $\sum_f\|p_fv\|^2$ control $\dist(v,\ran P\cap\ran T)^2$.
Finally $\sum_f p_f\le h(\id-T)$ gives the displayed estimate.

On the open-ended cylinder the resulting cut angle is bounded away from
one uniformly in the length. Use the same insertion identity and
disjoint-overlap average as in the proof of Theorem~\ref{th:main}, always
splitting the open direction. Each child has at most $3/5$ of its parent's
length, and the finitely many terminal lengths give a positive seed.
This proves a length-independent cylinder gap $\gamma_h>0$.
Closing the two ends adds the $h$ matching projectors. The closed Hamiltonian
dominates $\gamma_h(\id-P)+(\id-T)$, which has a gap by the angle estimate
above and the two-projection decomposition. Take the minimum over the
finitely many short circumferences. On a torus every site has degree four,
so the product of all edge determinants exhausts every degree and spans
the full kernel.
\end{proof}
\section{Exponential local indistinguishability in open boxes}
\label{sec:ltqo}

Write $B_x(r)=\{z\in\mathbb Z^2:\|z-x\|_\infty\le r\}$, and let $G_L$
denote the full ground projection of the open Hamiltonian on $L$.
Local topological quantum order is a sufficient local-order input in
stability results for frustration-free Hamiltonians~\cite{MZ}.
An infinite-volume state is frustration-free if it annihilates every bond
projection. Aronow and Lopatto proved uniqueness of this state
in~\cite[Theorem F.1]{AL}. Their equation~(F.1) bounds the total variation
of the classical marginal on a fixed central set by
$4(2M+1)(1-\delta)^{\lfloor M^{1/8}\rfloor}$ for sufficiently large $M$.
Sections F.2--F.3 then use informational completeness of the coherent
measurement to identify the quantum state. Here we condition on the
neighbours of the support of an observable. Those spins prepare a density
matrix on the support, which gives a quantitative estimate in operator norm.

\begin{theorem}[Local topological quantum order]\label{th:ltqo}
Let $b$ be as in Lemma~\ref{le:mix}, and let $\omega$ be the unique
infinite-volume frustration-free state. For every $x\in\mathbb Z^2$ and
integers $r\ge0$, $\ell\ge b+1$, set $B=B_x(r)$, $R=r+\ell$ and
$L=B_x(R)$. Every operator $A$ supported on $B$ satisfies
\begin{equation}\label{eq:ltqo-bound}
 \big\|G_L A G_L-\omega(A)G_L\big\|
 \le 2\|A\|\min\big\{1,\,4bR\,e^{-(\ell-1)/(8b)}\big\}.
\end{equation}
The estimate applies to complex observables and to the entire open-box
ground space.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.46cm,y=.46cm,font=\small]
  \fill[blue!5] (-3.4,-3.4) rectangle (3.4,3.4);
  \fill[orange!22] (-1.42,-1.42) rectangle (1.42,1.42);
  \draw[black!15,step=1] (-4,-4) grid (4,4);
  \draw[blue!65!black,dashed,thick] (-3.45,-3.45) rectangle (3.45,3.45);
  \foreach \i in {-4,...,4}{
    \foreach \j in {-4,...,4}{\fill[black!45] (\i,\j) circle (1.0pt);}
    \foreach \j in {-4,4}{\fill[black] (\i,\j) circle (1.6pt); \fill[black] (\j,\i) circle (1.6pt);}
  }
  \foreach \i in {-1,0,1}{
    \foreach \j in {-2,2}{
      \filldraw[fill=white,draw=blue!70!black,line width=.85pt] (\i,\j) circle (2.0pt);
      \filldraw[fill=white,draw=blue!70!black,line width=.85pt] (\j,\i) circle (2.0pt);
    }
  }
  \node[anchor=west] at (5.0,3.1) {\(\boldsymbol{O}=\partial L\): fixed outer spins \(\eta\)};
  \node[anchor=west,text=blue!65!black] at (5.0,1.05) {\(\boldsymbol{D}=L\setminus O\): intact classical box};
  \node[anchor=west] at (5.0,-1.05) {\(\boldsymbol{B}\): quantum sites supporting \(A\) (shaded)};
  \node[anchor=west,text=blue!70!black] at (5.0,-3.1) {\(\boldsymbol{S}\): exterior nearest neighbours of \(B\) (circles)};
\end{tikzpicture}
\caption{Conditioning on the outer layer gives a classical law on all of \(D\),
including the sites of \(B\). Its joint marginal on \(S\) mixes the quantum
states \(Q_s\) on \(B\). The four diagonal corners just outside \(B\) do not
meet it by a bond. The drawing illustrates incidence and is not to scale.}
\label{fig:ltqo}
\end{figure}
\begin{proof}
Let $O=\{z:\|z-x\|_\infty=R\}$, $D=L\setminus O$, and let
$S=\{z\notin B:\dist_1(z,B)=1\}$ be the ring of nearest neighbours of
$B$. Then $S\subset D$, including when $r=0$. We first bound the
\emph{joint} marginal on $S$ of the hard-boundary classical law on $D$ (Figure~\ref{fig:ltqo}).
The side length of $D$ is $2R-1\ge2b$. In the proof of
Lemma~\ref{le:mix}, take
$w_z=\exp[-\dist_\infty(z,S)/(8b)]$. Distance to $S$ is
1-Lipschitz, so a disagreement at $y$ can create only weights at most
$e^{1/4}w_y$ in an affected block. The interior removal rate is again
at least $1/3$ and the exterior injection rate at most $bw_y/6$.
The same stationary coupling inequality therefore bounds the weighted
Hamming Wasserstein distance by $(b/2)\sum_y w_y$, with the sum over the
changed exterior spins. A mismatch anywhere on $S$ has cost at least one.
All exterior neighbours of $D$ belong to $O$, which has $8R$ sites and
lies at $\ell^\infty$-distance at least $\ell-1$ from $S$. Thus, for
arbitrary hard configurations $\eta,\eta'$ on $O$,
\[
 \|\mu_D^\eta|_S-\mu_D^{\eta'}|_S\|_{\rm TV}
 \le \varepsilon,\qquad
 \varepsilon=\min\{1,4bR\,e^{-(\ell-1)/(8b)}\}.
\]

Write a ground vector on $L$ as $U_L f$, where $f$ is a polynomial on
the outer layer $O$. Insert the coherent resolution of the identity on
$L\setminus B$, leaving the quantum spins in $B$ unevaluated. Write
the classical spins after the sublattice sign change of
\cite[Appendix F.2]{AL}. For a configuration $s$ on $S$, evaluating
the exterior ends of all bonds crossing out of $B$, and retaining the
singlet factors internal to $B$, gives a vector $v_s$ on $B$. This
is a product of nonzero polynomials and hence is nonzero for every $s$.
The choices of spinor phases cancel in
$Q_s=|v_s\rangle\langle v_s|/\|v_s\|^2$.
The coherent identity on $B$ gives $\|v_s\|^2=c_B Z_B(s)$,
where $Z_B(s)$ is the classical partition function with these hard
neighbours and $c_B>0$ is independent of $s$.

In particular, fixing $\eta$ on $O$ prepares on $B$ the density matrix
\[
 \sigma_\eta=\int Q_s\,d(\mu_D^\eta|_S)(s).
\]
To see the measure in this formula, multiply the squared factors on
$D\setminus B$ and its bonds to $O$ by $\|v_s\|^2$.
The factor $Z_B(s)$ integrates exactly the missing sites and bonds
of the intact rectangle $D$. Its normalization is $Z_D(\eta)$.
Consequently there is a positive measure $d\tau(\eta)$ on $O$,
independent of $f$ and $A$, such that, for any two boundary polynomials,
\begin{equation}\label{eq:ltqo-preparation}
 \langle U_L g,A U_L f\rangle
  =\int \overline{g(\eta)}f(\eta)\,
          \Tr(A\sigma_\eta)\,d\tau(\eta).
\end{equation}
Here the boundary polynomial is evaluated at the coherent spinors
before the sublattice sign change, expressed as a function of $\eta$.
The measure $d\tau$ is the product area measure times $Z_D(\eta)$,
the bond weights within $O$, and a common positive normalization.
Taking $A=\id$ gives $\int |f|^2\,d\tau=\|U_L f\|^2$, so entangled
boundary polynomials have the same representation.

Each $Q_s$ has trace norm one, so
$\|\sigma_\eta-\sigma_{\eta'}\|_1\le2\varepsilon$.
For completeness, normalized open-box ground states on an exhaustion
have a locally convergent subsequence by finite-dimensional compactness
and a diagonal argument. The consistent limit annihilates every bond.
If $\omega$ is any such state, its restriction to $L$ is supported on
$G_L$, by positivity of the local Hamiltonian. Its restriction to $B$
is therefore a convex mixture of the $\sigma_\eta$ by
\eqref{eq:ltqo-preparation} and spectral decomposition. In particular
$|\Tr(A\sigma_\eta)-\omega(A)|\le2\varepsilon\|A\|$ for every $\eta$.
Subtract the identity case of \eqref{eq:ltqo-preparation} multiplied by
$\omega(A)$. Cauchy--Schwarz bounds the resulting matrix element by
$2\varepsilon\|A\|\,\|U_Lg\|\,\|U_Lf\|$. Supremizing over both
ground vectors proves \eqref{eq:ltqo-bound}. Any second frustration-free
state is also supported on $G_L$ upon restriction. Taking $\ell$ to
infinity for fixed $B$ gives equality on all local observables, and
hence uniqueness.
\end{proof}
\section{Stability of the gap on the infinite plane}
\label{sec:bulk}

Let $\Phi(x,n)$ be self-adjoint, supported on $B_x(n)$, for
$x\in\mathbb Z^2$ and integers $n\ge1$. Assume
$\|\Phi(x,n)\|\le J e^{-a n^\theta}$, uniformly in $x,n$, with
$J,a>0$ and $0<\theta\le1$. Onsite terms may be included at radius one.
The family defines the perturbation of the infinite-volume dynamics with
coupling $s$ as in~\cite[Assumption 2.6]{NSYbulk}.

\begin{corollary}[Bulk gap under local perturbations]\label{co:bulk}
Under $\mathbf{(H)}$, the frustration-free state $\omega$ on
$\mathbb Z^2$ has a positive gap $\gamma_0$ in its GNS Hamiltonian.
For each $0<\gamma<\gamma_0$ there is $s_0>0$ such that, for real
$|s|<s_0$, the spectral-flow state $\omega_s=\omega\circ\alpha_s$~\cite{BMNS} is
a ground state of the perturbed infinite-volume dynamics and its GNS
Hamiltonian has gap at least $\gamma$.
\end{corollary}
\begin{proof}
First take any local $A$ with $\omega(A)=0$. For increasing open
squares $L$ containing the support and all its neighbours, let
$P=G_L$. Frustration freeness gives $\omega(P)=1$. For the local
energy derivation $\delta(A)=[H_L,A]$, Theorem~\ref{th:main} yields
\[
 \omega(A^*\delta(A))=\omega(A^*H_L A)
 \ge g\bigl(\omega(A^*A)-\omega(A^*P A)\bigr).
\]
Here $\omega(A^*P A)$ is at most
$\|PAP\|^2$, since $\omega$ is supported on $P$. It tends to zero
by Theorem~\ref{th:ltqo}. This proves the GNS gap criterion
\cite[(2.22)]{NSYbulk} with $g>0$.

We check the one-term-per-site convention of the stability theorem.
On $\mathbb Z^2$ with the $\ell^\infty$ metric, let $h_x$ be half the
sum of the four bond projections around the unit plaquette with lower
left corner $x$. Every bond belongs to two plaquettes, so this defines
the same infinite interaction derivation. On a square $B_x(n)$, $n\ge1$,
formula (2.13) in~\cite{NSYbulk} keeps the plaquettes contained in the
square. Each boundary bond then has weight $1/2$ and each remaining bond
has weight one. The local kernel is exactly $G_{B_x(n)}$ and the local
gap is at least $g/2$ by Theorem~\ref{th:main}. Ball volumes grow
quadratically. Colour centres by both coordinates modulo $2n+1$.
Balls of a common colour are disjoint, and there are $(2n+1)^2$
colours. Thus the exponents in Assumption~2.3 can be taken as
$\nu=\zeta=2$ and $\alpha=0$ (with $\nu$ the volume exponent).

For the local-order condition (2.27) in that paper, put $t=m-k$ for
integer outer and inner radii $m\ge k$. If $t\ge b+1$,
Theorem~\ref{th:ltqo} bounds the norm by
$8b\|A\|(k+t)e^{-(t-1)/(8b)}$. Since
$k+t\le(1+k)^2(1+t)$, one may take
$G_0(t)=C_b e^{-t/(16b)}$ in (2.27), enlarging $C_b$ to cover the
trivial bound $2\|A\|$ for $0\le t<b+1$. At radius zero the full
one-site space is the local kernel. For real radii one takes
integer parts and enlarges $C_b$ once. All the moments of $G_0$ in
(2.26) are finite. The interaction radius, local gaps,
local order and perturbation bound now satisfy the hypotheses of
\cite[Theorems 2.8--2.9]{NSYbulk}. The latter theorem gives the stated
infinite-volume conclusion.
\end{proof}

\subsection*{Finite tori of arbitrary aspect ratio}
\begin{corollary}\label{co:stable-tori}
Assume $\mathbf{(H)}$ and fix $J,a>0$ and $0<\theta\le1$. On each
simple torus $C_h\times C_n$, $3\le h\le n$, let
$V=\sum_{x,r}\Phi(x,r)$, where $1\le r\le\lfloor n/2\rfloor$,
$\Phi(x,r)$ is self-adjoint and supported on the periodic
$\ell^\infty$ ball of radius $r$ at $x$, and
$\|\Phi(x,r)\|\le J e^{-a r^\theta}$. The terms may be chosen
independently on different tori. There are $s_*,g_*>0$, independent
of $h,n$ and of these choices, such that $H^{\rm tor}+sV$ has a unique
ground state and gap at least $g_*$ for all real $|s|\le s_*$.
\end{corollary}

\begin{proof}
We use the finite-volume stability theorem of Nachtergaele, Sims and
Young~\cite[Theorem 6.8]{NSYII}. For tori of unrestricted shape we need
two additional estimates: a common gap on the open cylinders that
occur as metric balls, and local indistinguishability even when the
inner observable winds around the short circle.

\paragraph{Uniform open-cylinder gaps.}
Let $g$ be the free-rectangle bound of Theorem~\ref{th:main}.
Fix an integer $\ell\ge2$ and consider $C_h\times[w]$ with
$h\ge2\ell+1$ and $w\ge2$. Translate an open $\ell\times w$ strip
around $C_h$. Write $c=\ell-1$, $\alpha=c/\ell$, and let $K_j$
be the strip Hamiltonian with bond weights one in the periodic
direction and $\alpha$ in the open direction. The weights are all
positive, so the strip kernel is unchanged and
$K_j^2\ge\alpha g K_j$. Each open-direction bond occurs $\ell$
times and each periodic-direction bond occurs $c$ times, giving
$\sum_j K_j=cH$, with $H$ the open-cylinder Hamiltonian.
In $\sum_jK_j^2$ each diagonal or disjoint-pair coefficient is at most
$c$: two open-direction bonds occur together at most $\ell$ times,
giving weight at most $\ell\alpha^2\le c$, and a pair containing a
periodic-direction bond occurs together at most $c$ times. Disjoint
projectors commute, so their anticommutators are positive.
For incident pairs of two open-direction bonds, two periodic-direction
bonds, or one of each, the coefficients are respectively
$c-\alpha$, $c-1$, and $c-\alpha$. A deficit of at most one in such
an anticommutator is bounded above in the comparison by $p_e+p_f$,
since $-(p_ep_f+p_fp_e)\le p_e+p_f$. Each bond has at most six
incident neighbours. Thus
\[
 \alpha gcH\le\sum_j K_j^2\le cH^2+6H,
 \qquad \operatorname{gap}(H)\ge\alpha g-6/c.
\]
Fix $\ell$ so that $6/c\le g/4$. For the finitely many shorter
circumferences $3\le h\le2\ell$, use the length-independent
open-cylinder gap proved in Theorem~\ref{th:torus} before adding the
closing matching, including its three-cycle case. Taking the minimum
with $g/4$ yields a common positive gap for all these open cylinders.

\paragraph{Classical mixing on open cylinders.}
Use the actual untransformed bond weights $1-u\cdot v$ on the
sphere. Let $b$ be the odd block scale of Section~\ref{sec:mix}.
For $h\ge4b+4$ and axial length at least $2b$, every heat-bath
square of side $\ell\in[b,2b]$ used in Lemma~\ref{le:mix}, with its
relevant exterior neighbours, lifts to a planar square with hard
exterior. The staggered spin flip is performed only on that local lift;
it preserves the Hamming cost and invokes $\mathbf{(H)}$ even if
$h$ is odd. Keep the endpoint-weighted starts in the open direction
and give each cyclic start weight one in the periodic direction.
For each length the periodic coordinate then has covering multiplicity
$\ell\in[b,2b]$ and exactly two adjacent outside starts, within the
bounds used in Lemma~\ref{le:mix}. With the same clock normalization
the covering rate is at least one, the rate of blocks adjacent to
an interior disagreement at most $48/b$, and the rate of blocks
affected by a changed hard exterior spin at most 12.
For a set $S$ of observed sites use weights
$w_z=\exp[-d_\infty(z,S)/(8b)]$, with open distance along the axis
and cyclic distance around the cylinder. The weighted cost of each
new discrepancy generated by one at $z$ is at most $4w_z/3$.
As in Lemma~\ref{le:mix}, this gives an interior removal rate at
least $1/3$ and exterior injection at most $bw_y/6$ for a changed
exterior site $y$. Path coupling, and then stationarity, bound the
weighted cost by $(b/2)\sum_y w_y$. Any mismatch on $S$ costs at
least one, so the same bound applies to total variation of the
\emph{joint} marginal on $S$.

For the finitely many smaller $h$, write
$B(x,y)=\prod_i(1-x_i\cdot y_i)$ for the interaction of adjacent
columns and $v(y)=\prod_i(1-y_i\cdot y_{i+1})$ for the cyclic column.
The two-step kernel
$L(x,z)=\int B(x,y)v(y)B(y,z)\,dy$ satisfies, uniformly in $x,z$,
\[
                     2^{-7h}\le L(x,z)\le 2^{3h}.
\]
Indeed choose each $y_i$ in order while avoiding the caps where a
factor for $x_i$, $z_i$, or an already chosen neighbour in $y$
is less than $1/4$. Each cap has area fraction $1/8$, and at most
four caps occur at each choice. On a set of measure at least $2^{-h}$,
all $3h$ factors are at least $1/4$. The upper bound uses that each
factor is at most two. For a given common message from the right,
the two-step transition out of a column $x$ has density proportional
to $L(x,z)F(z)$, where $F$ is a nonnegative density factor from the
remaining volume. Hence every row contains the same component of
mass at least $2^{-10h}$, with law $F(z)\,dz/\int F$. Two copies
can coalesce at this rate and then use identical future columns.
Change the left end and then the right end separately. This controls
the joint law of any two observed columns which are both at least
$a_0$ steps from either end by
$\min\{1,2(1-2^{-10h})^{\lfloor a_0/2\rfloor}\}$:
couple at a sampled column no later than the first observation from
the changed end, and sample the remaining columns jointly thereafter.
For small $h$ the minimum of these finitely many decay rates is positive.

\paragraph{Local order on every torus ball.}
Let $d=\lfloor n/2\rfloor$, $0\le k\le m\le d$,
and $A$ be supported in the $k$-ball. Let $P_m$ be the ground
projector for the sum of all bonds internal to the concentric
$m$-ball and $\omega_{h,n}$ the unperturbed torus ground-state
functional. If $2m+1<h$, the $m$-ball induces an open square, and
Theorem~\ref{th:ltqo} applies, replacing the reference expectation
by $\omega_{h,n}(A)$ at most doubling its error by frustration
freeness. At $m=0$ use the trivial norm bound. If $2m+1\ge n$, the
ball is the whole torus and the compression is exactly scalar by
Theorem~\ref{th:torus}.

In the remaining case the outer ball is an open cylinder of axial
length $2m+1$. Enlarge the support region to the entire inner cylinder
$I=C_h\times[-k,k]$, without changing $A$. Let $t=m-k$ and use the
trivial norm bound for $t\le1$. Otherwise let $S$ consist of the two
columns adjacent to $I$ and $O$ of the two outermost columns. In
the spinor representation the full kernel is the product of all
internal edge determinants times a residual polynomial on $O$.
Insert coherent resolutions on the complement of $I$. Given $S=s$,
the normalized state prepared on $I$ is $Q_s$; it depends only on
$s$ since precisely those columns carry the cross-interface
determinants. Its squared normalization before division is
proportional to the partition function on $I$ with that exterior,
which is positive since the bond factors are positive almost
everywhere for fixed $s$. After integrating the remaining columns
with $O=\eta$, the state is
$\sigma_\eta=\int Q_s\,d(\mu_D^\eta|_S)(s)$, with $D$ the
cylinder after removing $O$. In fact, before normalizing the
outer law, the coherent norm on $I$ restores exactly that inner
partition function. Thus, as in Section~\ref{sec:ltqo}, for
residual polynomials $f,g$ the matrix element of $A$ is
$\int\overline g f\,\operatorname{Tr}(A\sigma_\eta)\,d\tau(\eta)$,
where $\tau$ is positive and independent of $A,f,g$, and the
same formula with $A=\id$ is the physical inner product. No global
staggering is used on the cylinder.

If changing hard end columns changes the joint $S$ law by total
variation at most $\epsilon$, then
$\|\sigma_\eta-\sigma_{\eta'}\|_1\le2\epsilon$. The torus state
restricted to the outer ball is supported in its full local kernel
and hence its restriction to $I$ averages the same family of states.
The scalar difference in each integrand is at most
$2\epsilon\|A\|$. Cauchy--Schwarz on the two residual polynomials
gives this same bound for
$\|P_m A P_m-\omega_{h,n}(A)P_m\|$, also for non-self-adjoint $A$.
For $h\ge4b+4$ the open cylinder $D$ has length $2m-1\ge2b$.
The two end columns have $2h$ spins, each at axial distance at
least $t-1$ from $S$. The joint mixing bound therefore gives
$\epsilon\le\min\{1,bh e^{-(t-1)/(8b)}\}$. Use the two-step
coupling for the finitely many smaller $h$. Since
$h\le2m+1\le2(1+k)(1+t)$ in the cylinder case and the $k$-ball
has at least $k+1$ sites, absorption of $1+t$ into the exponential
and inclusion of the other ball shapes give common $C,c_0>0$ with
\[
 \|P_m A P_m-\omega_{h,n}(A)P_m\|
 \le |B_x(k)|\|A\|C e^{-c_0(m-k)} .
\]
Thus the indistinguishability radius in~\cite[Definition 2.1]{NSYII}
can be the full diameter $d$ at every centre.

\paragraph{Uniform stability.}
For the comparison regions in~\cite[(6.8)--(6.12)]{NSYII} take
the balls themselves. For $m\ge1$ their internal-bond sums have
a common positive gap by Theorems~\ref{th:main}, \ref{th:torus}
and the open-cylinder comparison above. Anchor each original bond
with half its weight at each endpoint, so the anchoring radius is one;
the comparison Hamiltonians still use all and only the original
bonds supported in each region. Ball volume is at most $(2m+1)^2$.
Colour the intersection graph of radius-$m$ balls by at most
$(4m+1)^2$ colours, since intersecting balls have centres within
distance $2m$. The volume and colouring exponents are two and the
local-gap exponent is zero.

For the perturbation bounds (6.14)--(6.15), take
$F(r)=e^{-a' r^\theta}(1+r)^{-4}$ with $a'=a/2^{1+\theta}$.
If a ball of radius $m$ contains a pair at distance $r$, then
$r\le2m$; the number of possible centres and the ball volume
are both $O((1+m)^2)$. After division by $F(r)$ at least
$e^{-a m^\theta/2}$ of the original exponential decay remains
to absorb the polynomial factors and sum over radii. The
$F$-function constants are uniform by the quadratic volume bound,
the triangle inequality and subadditivity of $r^\theta$.
Take $K=L=\lfloor d/3\rfloor$ for sufficiently large $d$.
All centres then belong to (6.6), and both cutoffs are at least
$\lceil d^{1/2}\rceil$. With exponential $\Omega$ and the
local gaps above, (6.38) and (6.41)--(6.43) give
Assumption 6.7 of~\cite{NSYII}.

For uniformity over the entire family, suppose that no common
positive threshold and gap exist. Choose tori, perturbations and
$|s_j|\le1/j$ with the two lowest eigenvalues (with multiplicity)
separated by less than $1/j$. Bounded diameters are excluded by
the unperturbed gap, Weyl's inequality and the bound
$\|V\|\le Jhn\sum_{m\ge1}e^{-a m^\theta}$. On an unbounded
subsequence the longer circle tends to infinity. Either take both
circumferences growing, with centred representatives exhausting
$\mathbb Z^2$, or take fixed shorter circumference $h$ and
exhaust $C_h\times\mathbb Z$. On fixed pairs and finite subsets
the respective ambient metrics and the original interactions
eventually agree; in both cases the subsequence satisfies the
conditions of Section 6 of~\cite{NSYII}. A common perturbation bound,
not convergence of the perturbations, is what Definition 6.5(v)
requires here. Absorb the sign of $s_j$ into $V_j$.
Theorem 6.8 gives uniform separation of the low-energy band from
the rest on this subsequence for sufficiently small perturbation
parameter. Its spectral projection has rank one by continuity
from the unperturbed rank-one ground projection. This contradicts
the chosen first gaps. Reducing the common threshold if necessary
gives the stated closed interval.
\end{proof}
\appendix
\section{The reference system}\label{sec:ref}
For every missing exterior edge choose a unit linear spinor factor at its
boundary site. If the retained factors at $x$ have product $L_x$, impose
one onsite orthogonal projector with kernel $L_x V_{4-\deg L_x}$.
With no retained factor this projector is zero. Equal factors at a corner
retain their multiplicity. All original edge and onsite projections have
unit coefficients. A site is saturated when every missing direction carries
a factor. We prove two facts about these auxiliary Hamiltonians.

\begin{lemma}\label{le:sat}
With every site saturated, the ground state is unique and the gap is bounded
below by $g_0>0$ for every $W,H\ge2$ and every choice of spinor factors.
\end{lemma}
\begin{proof}
The full product of edge determinants and onsite factors exhausts all degrees.
Its normalization $\Xi$ spans the joint kernel. The coherent integral for
$|\Xi|^2$ gives exactly the classical hard-boundary law after the sublattice
change of variables. Every exterior neighbour of a rectangle touches just one
internal site, hence arbitrary chosen exterior factors define a legal hard
configuration. Coherent evaluation divided by that of $\Xi$ defines an
isometry $J_\Xi$ from the physical space into $L^2(\mu)$, with
$J_\Xi\Xi=1$ (the zero set has measure zero).

For an updated square $R$ take $H_R$ to consist of every physical edge
touching $R$ and every onsite term in $R$, and let $P_R$ project onto
its kernel. Dividing a vector in this kernel by $\Xi$ leaves a function
of the exterior of $R$: the required factors exhaust each degree in $R$.
Writing $E_R$ for conditional expectation given that exterior yields
\[
 \|(\id-E_R)J_\Xi\phi\|^2
 \le \|(\id-P_R)\phi\|^2\le g_*^{-1}\langle\phi,H_R\phi\rangle .
\]
For our fixed $b$ only finitely many local block geometries occur, including
edges and corners. At each geometry the kernel is the image of multiplication
by the prescribed product from a fixed residual source. Its rank is constant
for all unit pin parameters, including coincidences. The onsite projectors
vary continuously, since the multiplication matrix $L$ has full column
rank and its range projector is $L(L^*L)^{-1}L^*$. Compactness thus gives
a common positive $g_*$ for the nonzero local spectra. Summing with the
rates of Lemma~\ref{le:mix} and using the covering bound of 32 for each
term gives $H\ge(g_*/64)(\id-|\Xi\rangle\langle\Xi|)$ whenever both
side lengths are at least $2b$.

For a fixed short side $h<2b$ take a column as a single classical variable.
Its interaction with its neighbour is $B(x,y)=\prod_{r=1}^h(1+x_r\cdot y_r)$.
Let $w_j(y)$ contain the within-column weights and any exterior factors.
The two-step kernel
\[
 L_j(x,z)=\int B(x,y)w_j(y)B(y,z)\,dy
\]
is continuous and everywhere positive, since each of finitely many factors
has a null zero set. Compactness and the finite column geometries give
$0<m_h\le L_j\le M_h$. Conditional on a common right boundary, the law
two columns forward has density proportional to $L_j(x,z)F(z)$ with the
same nonnegative right message $F$ for both left conditions. Both laws
therefore dominate $(m_h/M_h)F(z)\,dz/\int F$. Couple every second column
until agreement, then couple synchronously and fill the intermediate columns
by their conditional bridges. The expected number of changed columns is
at most $2M_h/m_h+3$, uniformly in the interval length. A changed right
condition is handled by reversal.

Set $D_h=2M_h/m_h+3$ and take an odd $b_h>12D_h$. For intervals of
odd length in $[b_h,2b_h]$, use the endpoint bonuses $b_h$ above. Give
each interval its starting weight divided by $k_hb_h$ as its continuous-time
clock rate, where $k_h$ is the number of allowed lengths. Each column is
covered at rate between one and four. Its neighbouring intervals have total
starting weight at most $2k_h+2b_h\le6k_h$, hence total rate at most $6/b_h$.
A single column discrepancy thus contracts at rate at least
$1-6D_h/b_h>1/2$. Each bond is charged at rate at most eight.
The updated blocks have bounded size depending on $h$, so the same
quantum comparison and compactness argument applies. If the length is also below
$2b_h$, compactness applies to the entire rectangle. Take the minimum over
the finitely many short sides. This argument obtains $g_0$ without using
any gap assumption for the free-boundary system.
\end{proof}

\begin{lemma}\label{le:release}
For each fixed $K$, suppose at most $K$ boundary sites retain only some
(possibly none) of their exterior factors. The gap is at least $g_K>0$,
uniformly in size, positions, spacings, and directions.
\end{lemma}
\begin{proof}
Induct on the number $j$ of exceptions, starting with
Lemma~\ref{le:sat}. Choose an exceptional $x$ and let $r\in\{1,2\}$ be
its number of free exterior slots. Take $S_*$ to be the sum of the edge
terms incident to $x$ and the current onsite terms in its closed star.
Write $P=\operatorname{proj}\ker S_*$. The star constraints mean precisely
divisibility by their product $B_*$, which includes each required
determinant and each onsite polynomial. The same finite-type constant-rank
argument as above gives $S_*\ge s(\id-P)$, uniformly over the pin parameters.
Expand $p=P\psi=\sum_{a=0}^r p_a$ with
$p_a=B_* e_a u_a$, where $(e_a)$ are the normalized monomials in $V_r$
at $x$ and $u_a$ have degree zero there. Enlarge the pin product at $x$
by the factors of $e_a$ to get a Hamiltonian $H_a$ with $j-1$ exceptions.
Then $p_a$ satisfies its enlarged onsite term and $N_a=\ker H_a\subset N=\ker H$.

For an edge $e$ outside $S_*$, its endpoints do not include $x$. On
identifying its endpoints, the product $B_*$ becomes a polynomial
$B_*^{(e)}$. Every star edge still has distinct endpoints because it
contains $x$, and each pin factor remains nonzero. Fusion commutes with
multiplication in the sense that fusing the product equals multiplying
the fused factors. Multiplication by $B_*^{(e)}$ is injective, and its
largest and smallest singular values have bounded ratio by compactness on
a star and at most one additional edge. All other variables are spectators.
In particular $e$ may meet another exceptional site adjacent to $x$.
Fusion acts only on the two endpoints of $e$, so the distinct $e_a$ at
$x$ remain orthogonal before multiplication by the fused star factors.
Since fusion's squared norm equals the energy of the corresponding highest
spin projector, there is a fixed $c>0$ with
$\|p_e p\|^2\ge c\sum_a\|p_e p_a\|^2$.
For a star-exterior onsite projector the same argument applies directly
because it commutes with star multiplication and the component split.
All the star terms vanish on $p_a$, including its new pin constraint.
Consequently
\[
 \langle p,Hp\rangle
 \ge c g_{j-1}\sum_a\dist(p_a,N_a)^2
 \ge d_j\,\dist(p,N)^2,\qquad d_j=cg_{j-1}/(r+1).
\]
For the last bound, sum nearest points in $N_a$ and use Cauchy--Schwarz.

For $\psi\perp N$, write $p=P\psi$, $u=\psi-p$ and
$E=\langle\psi,H\psi\rangle$. Since $N\subset\ran P$, $p\perp N$ and
$\|u\|^2\le E/s$. Projectors disjoint from the closed star commute with
$P$ and cannot have larger energy on $p$ than on $\psi$. Among the
remaining terms outside $S_*$ only a bounded number $D_*$ meet the
star. Each such projector $h'$ satisfies
$\|h'p\|^2\le2\|h'\psi\|^2+2\|u\|^2$. It follows that
\[
 \|\psi\|^2\le \big[s^{-1}+(2+2D_*/s)/d_j\big]E .
\]
Taking minima over the finite local types closes the induction. Only
$K=8$ is used in the proof of Theorem~\ref{th:main}.
\end{proof}

\section*{Acknowledgements}
The main results follow from the analytic estimates above together with the
classical hard-boundary coupling result established in the preprint of Aronow
and Lopatto~\cite{AL}. As supplementary
sanity checks on small volumes, exact rational calculations independently
verified all 78 independent entries of each of the cut-norm and
matching-energy forms in the 12-dimensional cut-source sector of the
$6\times 2$ rectangle, all 81 entries
of a $2\times 2$ wing partial trace, and all 25 entries of the central spin
density operator against the inner-neighbour preparation on a $5\times 5$
square.

OpenAI ChatGPT/Codex, Google Gemini, and CAS ScienceOne assisted with mathematical
exploration, verification code, and manuscript preparation. 

We thank P.~M. Aronow and Patrick Lopatto for making their preprint and
supporting materials available. Their Proposition~4.4 and verification of~(W)
supply the classical hypothesis of Corollary~\ref{co:physical}, and we also
draw on their description of open-box ground states in Appendix~F of~\cite{AL}.

\end{document}